\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\GK}{P_{\rm GK}}
\newcommand{\one}{\mathbf 1}
\newcommand{\rev}{\operatorname{rev}}
\title{The density of nontrivial Gauss--Kuzmin\\ permutation symmetries}
\author{Daniel Cahill\\\small Independent researcher, Ireland}
\date{Private manuscript for review --- 31 December 2026}
\begin{document}
\renewcommand{\labelitemi}{$\bullet$}
\maketitle
\begin{abstract}
Let $n\ge4$ be fixed. Singh, Zhang and Hildebrand conjectured that the proportion of length-$n$ continued-fraction digit strings in $\{1,\ldots,N\}^n$ having an equal Gauss--Kuzmin-measure rearrangement other than the original string and its reversal tends to zero. We prove the stronger bound $(n!-2)(2n-1)/N$. A characteristic polynomial of a string determines its path of adjacent variable pairs, up to reversal. Hence every other positional permutation gives a nonzero polynomial identity of total degree at most $2n-1$, to which the integer-grid zero bound applies. We also prove the equivalent conjecture for unordered samples of distinct digits. A companion Lean 4 proof verifies the finite counts and both unrestricted density limits, including the original distinct-measure threshold, by an alternative integer evaluation that detects adjacency.
\end{abstract}

\section{The conjectures and quantitative resolution}
For a positive integer string $a=(a_1,\ldots,a_n)$, let $\GK(a)$ be its continued-fraction cylinder probability under the Gauss--Kuzmin measure. Following Singh, Zhang and Hildebrand \cite[Definition 1.4]{SZH}, call the string \emph{exceptional} if there is a rearranged string $b$ with $b\ne a$, $b\ne\rev(a)$ and $\GK(b)=\GK(a)$. Distinct strings, rather than distinct positional permutations, are required; this matters for repeated digits.

Let $B(N,n)$ count exceptional strings in $[N]^n$, where $[N]=\{1,\ldots,N\}$. Conjecture 4 of \cite{SZH} asserts $B(N,n)/N^n\to0$ for every fixed $n\ge4$. For an increasing string of distinct digits let $\nu(a)$ be the number of distinct probabilities obtained by all $n!$ rearrangements. Section 6 defines
\[
 f(N,n)=\#\{1\le a_1<\cdots<a_n\le N:\nu(a)<n!/2\},
 \qquad \delta(N,n)=\frac{f(N,n)}{\binom Nn}.
\]
Their Conjecture 6 asserts $\delta(N,n)\to0$ for every fixed $n\ge4$.

\begin{theorem}\label{thm:main}
For every pair of integers $n\ge4$ and $N\ge1$,
\[
 B(N,n)\le (n!-2)(2n-1)N^{n-1},\qquad
 f(N,n)\le (n!-2)(2n-1)N^{n-1}.
\]
Both Conjectures 4 and 6 follow. Moreover, for $N\ge2n$,
\[
 \delta(N,n)\le \frac{2^n n!(n!-2)(2n-1)}{N}.
\]
\end{theorem}
The bound does not resolve the separate, sharper growth-exponent assertion in Conjecture 5(ii) of \cite{SZH}. Their examples of infinite exceptional families are consistent with the theorem: exceptional strings remain possible but have zero limiting density in this regime.

\section{Characteristic numbers and path rigidity}
For a list of indeterminates or ring elements $x_1,\dots,x_k$, write $K(x_1,\dots,x_k)$ for the continuant. Set $K(\varnothing)=1$ and $K(x_1)=x_1$, with the recurrence
\[
 K(x_1,\ldots,x_k)=x_1K(x_2,\ldots,x_k)+K(x_3,\ldots,x_k)
 \quad(k\ge2).
\]
The recurrence is equivalently the usual expansion from the right. It follows either from multiplication of the convergent matrices or from the standard matching expansion of a continuant: sum the products of variables at uncovered vertices over all matchings of the path on the list positions. A matching leaves the first vertex uncovered or matches it to its immediate successor. This gives the two terms in the recurrence.

For $n\ge4$, define
\[
 q=K(x_1,\ldots,x_n),\quad
 p=K(x_2,\ldots,x_n),\quad q'=K(x_1,\ldots,x_{n-1}).
\]
These are the relevant entries in the convergent matrix
\[
 C(x)=
 \begin{pmatrix}p'&p\\q'&q\end{pmatrix}
 =\prod_{i=1}^{n}\begin{pmatrix}0&1\\1&x_i\end{pmatrix}.
\]
In particular, the characteristic number of \cite[Definition 5.1]{SZH} is the evaluation of
\begin{equation}
 \chi(x)=(q+p)(q+q').\label{eq:chi}
\end{equation}
The cylinder formula \cite[Eq.~(5.1), Lemma 5.2]{SZH} is
\begin{equation}
 \GK(a)=\left|\log_2\left(1+\frac{(-1)^n}{\chi(a)}\right)\right|.\label{eq:gk}
\end{equation}
It gives $\GK(a)=\GK(b)$ if and only if $\chi(a)=\chi(b)$ for positive strings of the same length. Indeed the characteristic numbers exceed one; for a fixed parity the two logarithms have the same sign, so equality of their absolute values implies equality of their arguments. Formula \eqref{eq:gk} and the analytic cylinder evaluation are credited to the source, not claimed as new results.

\begin{lemma}[Polynomial path rigidity]\label{lem:rigid}
Let $\sigma$ be a permutation of $\{1,\ldots,n\}$, $n\ge4$. If
$\chi(x_{\sigma(1)},\ldots,x_{\sigma(n)})=\chi(x_1,\ldots,x_n)$
as polynomials, then $\sigma$ is the identity or reversal.
\end{lemma}
\begin{proof}
Put $Q=\prod_{i=1}^n x_i$, and use $Q/x_i$ and $Q^2/(x_ix_j)$ as shorthand for monomials with the indicated exponents reduced. The matching expansion gives the top homogeneous term of $q$ as $Q$, and its next term as
$\sum_{i=1}^{n-1}Q/(x_ix_{i+1})$ in degree $n-2$. All its other terms have degrees at most $n-4$. The top terms of $p,q'$ are respectively $Q/x_1,Q/x_n$, with remaining degrees at most $n-3$. Expanding \eqref{eq:chi}, its degree-$2n$ term is $Q^2$, its degree-$2n-1$ term is $Q^2/x_1+Q^2/x_n$, and its degree-$2n-2$ term is
\[
 2\sum_{i=1}^{n-1}\frac{Q^2}{x_ix_{i+1}}+\frac{Q^2}{x_1x_n}.
\]
No term of $qp$ or $qq'$ has this last degree, since these products contain only odd degrees. Thus for any distinct $i,j$, the coefficient of $Q^2/(x_ix_j)$ is
\begin{equation}
 2\one_{\{i,j\}\text{ is a path edge}}+\one_{\{i,j\}=\{1,n\}}.\label{eq:coeff}
\end{equation}
Coefficients at least two identify the undirected adjacency relation. If the polynomials agree, then the path with ordering $(\sigma(1),\ldots,\sigma(n))$ has the identical undirected edge set. Its first vertex must be an endpoint of the original path. Beginning at either endpoint, the next unvisited neighbor is unique at each step. The two possibilities are precisely the original order and its reversal.
\end{proof}
Consequently, for every other permutation,
\begin{equation}
 D_\sigma(x)=\chi(x_{\sigma(1)},\ldots,x_{\sigma(n)})-\chi(x)
 \quad\text{is nonzero, with}\quad \deg D_\sigma\le 2n-1.\label{eq:degree}
\end{equation}
The degree bound holds because the common top term $Q^2$ cancels.

\section{The grid bound and the density limits}
A nonzero polynomial over $\mathbb Q$ of total degree $d$ in $r$ variables has at most $dN^{r-1}$ zeros on a product of an $N$-element subset of $\mathbb Q$ with itself $r$ times. This is the integer-grid case of the Schwartz--Zippel bound \cite{Schwartz,Zippel}. For completeness, the univariate case is the usual distinct-root bound. For $r>1$ let $e$ be the degree in the last variable and $A$ the corresponding nonzero leading coefficient in the first $r-1$ variables, of degree at most $d-e$. By induction at most $(d-e)N^{r-2}$ choices of the first $r-1$ variables annihilate $A$. Each such tuple contributes at most $N$ zeros, and each other tuple contributes at most $e$. The total is bounded by
\[
 N(d-e)N^{r-2}+eN^{r-1}=dN^{r-1}.
\]
This argument includes $e=0$ and constant nonzero leading coefficients.

If $a$ is an exceptional string, choose a rearrangement $b$ witnessing the definition and a permutation $\sigma$ of its positions with $b_i=a_{\sigma(i)}$. It cannot be the identity or reversal since these give the excluded strings. From \eqref{eq:gk}, $D_\sigma(a)=0$. These conditions remain true for repeated digits: the positional union bound may overcount, but never omits an exceptional string. There are $n!-2$ nontrivial positional permutations, and \eqref{eq:degree} bounds each zero count by $(2n-1)N^{n-1}$. The first inequality of Theorem~\ref{thm:main} follows by the union bound. Dividing by $N^n$ proves Conjecture 4.

For an injective string with $n\ge4$, divide the $n!$ rearrangements into reversal pairs. Every pair has equal $\GK$ (the continuant reversal identity exchanges $p$ and $q'$ while fixing $q$); no pair consists of a single string since the digits are distinct. Hence $\nu(a)\le n!/2$. Strict inequality holds exactly when two different pairs have equal probability, equivalently some ordering of the same sample is exceptional. The map taking an injective exceptional word to its set of digits is surjective onto the exceptional $n$-element samples. Each sample has a unique increasing ordering. This proves $f(N,n)\le B(N,n)$ and the second bound. For $N\ge2n$,
\[
 \binom{N}{n}=\frac{N(N-1)\cdots(N-n+1)}{n!}\ge\frac{(N/2)^n}{n!}.
\]
Dividing yields the stated inequality for $\delta(N,n)$ and proves Conjecture 6.

\section{Exact formal verification}
The companion Lean 4 source implements a second proof of Lemma~\ref{lem:rigid} by evaluating the characteristic polynomial in a way that avoids computing its homogeneous coefficients. Here is that proof.

A nonidentity, nonreversal ordering has an adjacent pair $x,y$ that is not adjacent in the original order. Evaluate the variables indexed by $x,y$ at zero and all others at an integer $T>2^{n+1}$; zero values are used only to separate polynomials, not as continued-fraction digits. In the ordering with the adjacent pair, the matching using that edge and no others contributes $T^{n-2}$ to $q$. All contributions are nonnegative, so the characteristic number is at least $T^{2(n-2)}$.

In the ordering where these zero variables are not adjacent, any nonzero matching contribution to $q$ must cover both zero vertices, hence uses at least two edges and has degree at most $n-4$ in $T$. A matching contribution to either endpoint-deleted continuant $p,q'$ must cover at least one zero vertex, so its degree is at most $n-3$. A path of length $k$ has at most $2^k$ matchings by the two-term recurrence. Each continuant is thus bounded above by $2^nT^{n-3}$, using $T\ge1$. The characteristic number of this other order is at most
\[
 \big(2^{n+1}T^{n-3}\big)^2<T^{2(n-2)}.
\]
The evaluation witnesses a nonzero difference polynomial, for arbitrary $n$. The degree cancellation in \eqref{eq:degree} is verified separately by recursive bounds on $K-Q$.

The project pins Lean 4.19.0 and Mathlib commit\par
{\small\texttt{c44e0c8ee63ca166450922a373c7409c5d26b00b}.}\par
 It uses Mathlib's kernel-checked \texttt{MvPolynomial.schwartz\_zippel\_totalDegree}. Its main checked statements are:
\begin{itemize}
\item \texttt{GK.delta\_nonzero}, \texttt{GK.delta\_degree}: the unrestricted polynomial separation and degree bound;
\item \texttt{GK.characteristic\_correspondence}, \texttt{GK.PGK\_eq\_iff}: the convergent-matrix entry identity and same-length characteristic-number equivalence for the explicit source probability formula;
\item \texttt{GK.badWords\_card\_le}, \texttt{GK.conjecture4}: the finite word bound and the exact density limit;
\item \texttt{GK.nu\_lt\_iff\_exceptional}, \texttt{GK.sorted\_card\_eq}, \texttt{GK.conjecture6\_original}: the strict distinct-measure threshold, increasing-tuple count, and original density limit.
\end{itemize}
The formal proof represents each positive integer word as a function $\mathrm{Fin}\,n\to\mathbb Z$ on the finite grid $[1,N]$. It defines the exact logarithmic probability formula \eqref{eq:gk}, uses reversal pairs selected by ordering their first and last positions, and identifies the count of strictly increasing tuples with the set count. In particular it verifies the original $\nu<n!/2$ condition, not just an approximation using positional permutations. The companion proof checks the numerical formula, but does not rederive the analytic integration over continued-fraction cylinders behind the cited formula. The source archive includes clean build instructions and the axiom audit; no finite search or external solver is assumed in the theorems.

\section*{Declarations}
This private manuscript is supplied for mathematical review. AI tools assisted in developing the proof, preparing the manuscript and formalising the result. The public mathematical sources and established identities are cited above. The accompanying source permits independent replay. The originality claim is limited to the specific stated density resolution; a literature search is not a guarantee of absolute priority. No claim is made for Conjecture 5(ii).

\end{document}